\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{15 December 2026}
\begin{document}
\title[Seven hendecagons and exact hull areas]{Seven hendecagons and exact hull areas\\ of regular polygon animals}
\begin{abstract}
We count $17\,507$ free edge-connected animals of seven regular
hendecagons. Exactly six contain a pair of cells without a shared
edge whose open circumdisks intersect. Two pairs touch and four
are strictly separated. The stronger disk exclusion therefore
gives exactly the earlier published count $17\,501$. We identify
the six paths by their turns and verify them independently of
the census. We also certify the maxima and multiplicities of
The monograph's Table II.1 and give the corresponding minima, with exact
area expressions and all extremizers in a machine-readable table.
\end{abstract}
\maketitle

\section{The discrepancy}

A cell is a regular $k$-gon of circumradius one. An animal is a
finite set of cells with disjoint interiors, connected by full
common edges. Boundary contacts between other cells are allowed.
We count up to all Euclidean isometries, including reflections.
The authors of the enumeration study \cite[Table 1]{KK} give $17\,501$ animals with
$k=11$ and $n=7$. \cite[Section II.13]{K} reports a later
calculation giving $17\,507$ and describes two cases involving
vertex contacts. The following result separates the counting
question from the possible cause of the earlier discrepancy.

\begin{theorem}\label{eleven}
There are $17\,507$ seven-cell hendecagon animals. Exactly two
have nonedge boundary contacts. Exactly six have a pair without
a common edge at center distance less than two. In each of the
six the full-edge graph is a path and the pair consists of its
ends. Thus forbidding nonedge contacts gives $17\,505$, whereas
requiring disjoint open circumdisks for every nonedge pair gives
$17\,501$.
\end{theorem}

The latter rule gives a precise geometric distinction of the
right size. The counts alone cannot identify which individual
figures an older computation generated. In particular we do not
assert that the implementation in \cite{KK} used the disk rule.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.44]
\path[use as bounding box] (-4.1,-4.1) rectangle (4.1,4.1);
\draw[fill=blue!23,line width=.4pt] (-1.29553,2.04435)--(-1.60017,2.51837)--(-2.11271,2.75244)--(-2.67044,2.67225)--(-3.09628,2.30326)--(-3.25503,1.76262)--(-3.09628,1.22198)--(-2.67044,0.85299)--(-2.11271,0.77280)--(-1.60017,1.00687)--(-1.29553,1.48089)--cycle;
\draw[fill=black!4,line width=.4pt] (0.66396,1.76262)--(0.50521,2.30326)--(0.07937,2.67225)--(-0.47836,2.75244)--(-0.99090,2.51837)--(-1.29553,2.04435)--(-1.29553,1.48089)--(-0.99090,1.00687)--(-0.47836,0.77280)--(0.07937,0.85299)--(0.50521,1.22198)--cycle;
\draw[fill=black!4,line width=.4pt] (1.88012,0.59408)--(1.57549,1.06810)--(1.06294,1.30217)--(0.50521,1.22198)--(0.07937,0.85299)--(-0.07937,0.31235)--(0.07937,-0.22830)--(0.50521,-0.59729)--(1.06294,-0.67748)--(1.57549,-0.44340)--(1.88012,0.03061)--cycle;
\draw[fill=black!4,line width=.4pt] (3.53498,-0.72514)--(3.37623,-0.18450)--(2.95040,0.18450)--(2.39267,0.26469)--(1.88012,0.03061)--(1.57549,-0.44340)--(1.57549,-1.00687)--(1.88012,-1.48089)--(2.39267,-1.71496)--(2.95040,-1.63477)--(3.37623,-1.26578)--cycle;
\draw[fill=black!4,line width=.4pt] (1.88012,-1.48089)--(1.57549,-1.00687)--(1.06294,-0.77280)--(0.50521,-0.85299)--(0.07937,-1.22198)--(-0.07937,-1.76262)--(0.07937,-2.30326)--(0.50521,-2.67225)--(1.06294,-2.75244)--(1.57549,-2.51837)--(1.88012,-2.04435)--cycle;
\draw[fill=black!4,line width=.4pt] (0.07937,-1.22198)--(-0.07937,-0.68134)--(-0.50521,-0.31235)--(-1.06294,-0.23216)--(-1.57549,-0.46623)--(-1.88012,-0.94025)--(-1.88012,-1.50371)--(-1.57549,-1.97773)--(-1.06294,-2.21180)--(-0.50521,-2.13161)--(-0.07937,-1.76262)--cycle;
\draw[fill=orange!38,line width=.4pt] (-1.57549,0.09724)--(-1.88012,0.57125)--(-2.39267,0.80533)--(-2.95040,0.72514)--(-3.37623,0.35615)--(-3.53498,-0.18450)--(-3.37623,-0.72514)--(-2.95040,-1.09413)--(-2.39267,-1.17432)--(-1.88012,-0.94025)--(-1.57549,-0.46623)--cycle;
\node at (0,-4.4) {\small\texttt{000413253442}};\end{tikzpicture}%
\begin{tikzpicture}[scale=.44]
\path[use as bounding box] (-4.1,-4.1) rectangle (4.1,4.1);
\draw[fill=blue!23,line width=.4pt] (1.45576,0.89308)--(1.15113,1.36710)--(0.63859,1.60117)--(0.08086,1.52098)--(-0.34498,1.15199)--(-0.50373,0.61135)--(-0.34498,0.07071)--(0.08086,-0.29828)--(0.63859,-0.37847)--(1.15113,-0.14440)--(1.45576,0.32962)--cycle;
\draw[fill=black!4,line width=.4pt] (3.41526,0.61135)--(3.25651,1.15199)--(2.83067,1.52098)--(2.27294,1.60117)--(1.76040,1.36710)--(1.45576,0.89308)--(1.45576,0.32962)--(1.76040,-0.14440)--(2.27294,-0.37847)--(2.83067,-0.29828)--(3.25651,0.07071)--cycle;
\draw[fill=black!4,line width=.4pt] (2.57758,-0.85249)--(2.27294,-0.37847)--(1.76040,-0.14440)--(1.20267,-0.22459)--(0.77683,-0.59358)--(0.61808,-1.13422)--(0.77683,-1.67486)--(1.20267,-2.04385)--(1.76040,-2.12404)--(2.27294,-1.88997)--(2.57758,-1.41595)--cycle;
\draw[fill=black!4,line width=.4pt] (0.77683,-1.67486)--(0.61808,-1.13422)--(0.19224,-0.76523)--(-0.36549,-0.68504)--(-0.87803,-0.91911)--(-1.18266,-1.39313)--(-1.18266,-1.95660)--(-0.87803,-2.43061)--(-0.36549,-2.66468)--(0.19224,-2.58450)--(0.61808,-2.21550)--cycle;
\draw[fill=black!4,line width=.4pt] (-1.18266,-1.39313)--(-1.48730,-0.91911)--(-1.99984,-0.68504)--(-2.55757,-0.76523)--(-2.98341,-1.13422)--(-3.14216,-1.67486)--(-2.98341,-2.21550)--(-2.55757,-2.58450)--(-1.99984,-2.66468)--(-1.48730,-2.43061)--(-1.18266,-1.95660)--cycle;
\draw[fill=black!4,line width=.4pt] (-1.41526,0.22459)--(-1.57400,0.76523)--(-1.99984,1.13422)--(-2.55757,1.21441)--(-3.07012,0.98034)--(-3.37475,0.50632)--(-3.37475,-0.05714)--(-3.07012,-0.53116)--(-2.55757,-0.76523)--(-1.99984,-0.68504)--(-1.57400,-0.31605)--cycle;
\draw[fill=orange!38,line width=.4pt] (-0.19910,1.95660)--(-0.50373,2.43061)--(-1.01627,2.66468)--(-1.57400,2.58450)--(-1.99984,2.21550)--(-2.15859,1.67486)--(-1.99984,1.13422)--(-1.57400,0.76523)--(-1.01627,0.68504)--(-0.50373,0.91911)--(-0.19910,1.39313)--cycle;
\node at (0,-4.4) {\small\texttt{00041334495c}};\end{tikzpicture}%
\begin{tikzpicture}[scale=.44]
\path[use as bounding box] (-4.1,-4.1) rectangle (4.1,4.1);
\draw[fill=blue!23,line width=.4pt] (0.19910,1.95660)--(-0.10554,2.43061)--(-0.61808,2.66468)--(-1.17581,2.58450)--(-1.60165,2.21550)--(-1.76040,1.67486)--(-1.60165,1.13422)--(-1.17581,0.76523)--(-0.61808,0.68504)--(-0.10554,0.91911)--(0.19910,1.39313)--cycle;
\draw[fill=black!4,line width=.4pt] (2.15859,1.67486)--(1.99984,2.21550)--(1.57400,2.58450)--(1.01627,2.66468)--(0.50373,2.43061)--(0.19910,1.95660)--(0.19910,1.39313)--(0.50373,0.91911)--(1.01627,0.68504)--(1.57400,0.76523)--(1.99984,1.13422)--cycle;
\draw[fill=black!4,line width=.4pt] (3.37475,0.50632)--(3.07012,0.98034)--(2.55757,1.21441)--(1.99984,1.13422)--(1.57400,0.76523)--(1.41526,0.22459)--(1.57400,-0.31605)--(1.99984,-0.68504)--(2.55757,-0.76523)--(3.07012,-0.53116)--(3.37475,-0.05714)--cycle;
\draw[fill=black!4,line width=.4pt] (3.14216,-1.67486)--(2.98341,-1.13422)--(2.55757,-0.76523)--(1.99984,-0.68504)--(1.48730,-0.91911)--(1.18266,-1.39313)--(1.18266,-1.95660)--(1.48730,-2.43061)--(1.99984,-2.66468)--(2.55757,-2.58450)--(2.98341,-2.21550)--cycle;
\draw[fill=black!4,line width=.4pt] (1.18266,-1.39313)--(0.87803,-0.91911)--(0.36549,-0.68504)--(-0.19224,-0.76523)--(-0.61808,-1.13422)--(-0.77683,-1.67486)--(-0.61808,-2.21550)--(-0.19224,-2.58450)--(0.36549,-2.66468)--(0.87803,-2.43061)--(1.18266,-1.95660)--cycle;
\draw[fill=black!4,line width=.4pt] (-0.61808,-1.13422)--(-0.77683,-0.59358)--(-1.20267,-0.22459)--(-1.76040,-0.14440)--(-2.27294,-0.37847)--(-2.57758,-0.85249)--(-2.57758,-1.41595)--(-2.27294,-1.88997)--(-1.76040,-2.12404)--(-1.20267,-2.04385)--(-0.77683,-1.67486)--cycle;
\draw[fill=orange!38,line width=.4pt] (-1.45576,0.89308)--(-1.76040,1.36710)--(-2.27294,1.60117)--(-2.83067,1.52098)--(-3.25651,1.15199)--(-3.41526,0.61135)--(-3.25651,0.07071)--(-2.83067,-0.29828)--(-2.27294,-0.37847)--(-1.76040,-0.14440)--(-1.45576,0.32962)--cycle;
\node at (0,-4.4) {\small\texttt{000611233440}};\end{tikzpicture}\\[5pt]
\begin{tikzpicture}[scale=.44]
\path[use as bounding box] (-4.1,-4.1) rectangle (4.1,4.1);
\draw[fill=blue!23,line width=.4pt] (0.83125,1.43785)--(0.52662,1.91187)--(0.01407,2.14594)--(-0.54366,2.06575)--(-0.96949,1.69676)--(-1.12824,1.15612)--(-0.96949,0.61548)--(-0.54366,0.24649)--(0.01407,0.16630)--(0.52662,0.40037)--(0.83125,0.87439)--cycle;
\draw[fill=black!4,line width=.4pt] (2.79075,1.15612)--(2.63200,1.69676)--(2.20616,2.06575)--(1.64843,2.14594)--(1.13588,1.91187)--(0.83125,1.43785)--(0.83125,0.87439)--(1.13588,0.40037)--(1.64843,0.16630)--(2.20616,0.24649)--(2.63200,0.61548)--cycle;
\draw[fill=black!4,line width=.4pt] (3.02334,-0.46160)--(2.71871,0.01242)--(2.20616,0.24649)--(1.64843,0.16630)--(1.22259,-0.20269)--(1.06385,-0.74333)--(1.22259,-1.28397)--(1.64843,-1.65296)--(2.20616,-1.73315)--(2.71871,-1.49908)--(3.02334,-1.02506)--cycle;
\draw[fill=black!4,line width=.4pt] (1.80718,-2.19360)--(1.64843,-1.65296)--(1.22259,-1.28397)--(0.66486,-1.20378)--(0.15232,-1.43785)--(-0.15232,-1.91187)--(-0.15232,-2.47534)--(0.15232,-2.94935)--(0.66486,-3.18343)--(1.22259,-3.10324)--(1.64843,-2.73425)--cycle;
\draw[fill=black!4,line width=.4pt] (0.15232,-0.87439)--(-0.15232,-0.40037)--(-0.66486,-0.16630)--(-1.22259,-0.24649)--(-1.64843,-0.61548)--(-1.80718,-1.15612)--(-1.64843,-1.69676)--(-1.22259,-2.06575)--(-0.66486,-2.14594)--(-0.15232,-1.91187)--(0.15232,-1.43785)--cycle;
\draw[fill=black!4,line width=.4pt] (-1.06385,0.29415)--(-1.22259,0.83479)--(-1.64843,1.20378)--(-2.20616,1.28397)--(-2.71871,1.04990)--(-3.02334,0.57588)--(-3.02334,0.01242)--(-2.71871,-0.46160)--(-2.20616,-0.69567)--(-1.64843,-0.61548)--(-1.22259,-0.24649)--cycle;
\draw[fill=orange!38,line width=.4pt] (-0.83125,2.47534)--(-1.13588,2.94935)--(-1.64843,3.18343)--(-2.20616,3.10324)--(-2.63200,2.73425)--(-2.79075,2.19360)--(-2.63200,1.65296)--(-2.20616,1.28397)--(-1.64843,1.20378)--(-1.13588,1.43785)--(-0.83125,1.91187)--cycle;
\node at (0,-4.4) {\small\texttt{00061123344k}};\end{tikzpicture}%
\begin{tikzpicture}[scale=.44]
\path[use as bounding box] (-4.1,-4.1) rectangle (4.1,4.1);
\draw[fill=blue!23,line width=.4pt] (0.83125,2.47534)--(0.52662,2.94935)--(0.01407,3.18343)--(-0.54366,3.10324)--(-0.96949,2.73425)--(-1.12824,2.19360)--(-0.96949,1.65296)--(-0.54366,1.28397)--(0.01407,1.20378)--(0.52662,1.43785)--(0.83125,1.91187)--cycle;
\draw[fill=black!4,line width=.4pt] (2.79075,2.19360)--(2.63200,2.73425)--(2.20616,3.10324)--(1.64843,3.18343)--(1.13588,2.94935)--(0.83125,2.47534)--(0.83125,1.91187)--(1.13588,1.43785)--(1.64843,1.20378)--(2.20616,1.28397)--(2.63200,1.65296)--cycle;
\draw[fill=black!4,line width=.4pt] (3.02334,0.57588)--(2.71871,1.04990)--(2.20616,1.28397)--(1.64843,1.20378)--(1.22259,0.83479)--(1.06385,0.29415)--(1.22259,-0.24649)--(1.64843,-0.61548)--(2.20616,-0.69567)--(2.71871,-0.46160)--(3.02334,0.01242)--cycle;
\draw[fill=black!4,line width=.4pt] (1.80718,-1.15612)--(1.64843,-0.61548)--(1.22259,-0.24649)--(0.66486,-0.16630)--(0.15232,-0.40037)--(-0.15232,-0.87439)--(-0.15232,-1.43785)--(0.15232,-1.91187)--(0.66486,-2.14594)--(1.22259,-2.06575)--(1.64843,-1.69676)--cycle;
\draw[fill=black!4,line width=.4pt] (0.15232,-1.91187)--(-0.15232,-1.43785)--(-0.66486,-1.20378)--(-1.22259,-1.28397)--(-1.64843,-1.65296)--(-1.80718,-2.19360)--(-1.64843,-2.73425)--(-1.22259,-3.10324)--(-0.66486,-3.18343)--(-0.15232,-2.94935)--(0.15232,-2.47534)--cycle;
\draw[fill=black!4,line width=.4pt] (-1.06385,-0.74333)--(-1.22259,-0.20269)--(-1.64843,0.16630)--(-2.20616,0.24649)--(-2.71871,0.01242)--(-3.02334,-0.46160)--(-3.02334,-1.02506)--(-2.71871,-1.49908)--(-2.20616,-1.73315)--(-1.64843,-1.65296)--(-1.22259,-1.28397)--cycle;
\draw[fill=orange!38,line width=.4pt] (-0.83125,1.43785)--(-1.13588,1.91187)--(-1.64843,2.14594)--(-2.20616,2.06575)--(-2.63200,1.69676)--(-2.79075,1.15612)--(-2.63200,0.61548)--(-2.20616,0.24649)--(-1.64843,0.16630)--(-1.13588,0.40037)--(-0.83125,0.87439)--cycle;
\node at (0,-4.4) {\small\texttt{000611233459}};\end{tikzpicture}%
\begin{tikzpicture}[scale=.44]
\path[use as bounding box] (-4.1,-4.1) rectangle (4.1,4.1);
\draw[fill=blue!23,line width=.4pt] (0.98357,1.95660)--(0.67894,2.43061)--(0.16639,2.66468)--(-0.39134,2.58450)--(-0.81718,2.21550)--(-0.97592,1.67486)--(-0.81718,1.13422)--(-0.39134,0.76523)--(0.16639,0.68504)--(0.67894,0.91911)--(0.98357,1.39313)--cycle;
\draw[fill=black!4,line width=.4pt] (2.94306,1.67486)--(2.78431,2.21550)--(2.35848,2.58450)--(1.80075,2.66468)--(1.28820,2.43061)--(0.98357,1.95660)--(0.98357,1.39313)--(1.28820,0.91911)--(1.80075,0.68504)--(2.35848,0.76523)--(2.78431,1.13422)--cycle;
\draw[fill=black!4,line width=.4pt] (3.17565,0.05714)--(2.87102,0.53116)--(2.35848,0.76523)--(1.80075,0.68504)--(1.37491,0.31605)--(1.21616,-0.22459)--(1.37491,-0.76523)--(1.80075,-1.13422)--(2.35848,-1.21441)--(2.87102,-0.98034)--(3.17565,-0.50632)--cycle;
\draw[fill=black!4,line width=.4pt] (1.95949,-1.67486)--(1.80075,-1.13422)--(1.37491,-0.76523)--(0.81718,-0.68504)--(0.30463,-0.91911)--(0.00000,-1.39313)--(0.00000,-1.95660)--(0.30463,-2.43061)--(0.81718,-2.66468)--(1.37491,-2.58450)--(1.80075,-2.21550)--cycle;
\draw[fill=black!4,line width=.4pt] (-0.00000,-1.39313)--(-0.30463,-0.91911)--(-0.81718,-0.68504)--(-1.37491,-0.76523)--(-1.80075,-1.13422)--(-1.95949,-1.67486)--(-1.80075,-2.21550)--(-1.37491,-2.58450)--(-0.81718,-2.66468)--(-0.30463,-2.43061)--(-0.00000,-1.95660)--cycle;
\draw[fill=black!4,line width=.4pt] (-1.21616,-0.22459)--(-1.37491,0.31605)--(-1.80075,0.68504)--(-2.35848,0.76523)--(-2.87102,0.53116)--(-3.17565,0.05714)--(-3.17565,-0.50632)--(-2.87102,-0.98034)--(-2.35848,-1.21441)--(-1.80075,-1.13422)--(-1.37491,-0.76523)--cycle;
\draw[fill=orange!38,line width=.4pt] (-0.98357,1.95660)--(-1.28820,2.43061)--(-1.80075,2.66468)--(-2.35848,2.58450)--(-2.78431,2.21550)--(-2.94306,1.67486)--(-2.78431,1.13422)--(-2.35848,0.76523)--(-1.80075,0.68504)--(-1.28820,0.91911)--(-0.98357,1.39313)--cycle;
\node at (0,-4.4) {\small\texttt{00061336495c}};\end{tikzpicture}%
\caption{The six paths, with the two end cells shaded. Labels
are the canonical codes of Section~\ref{census}. The drawings
are illustrative. Contact is decided algebraically.}
\end{figure}

\section{A separate short-path calculation}

Let $\theta=\pi/11$, $z=e^{\mathrm i\theta}$ and $c=\cos\theta$.
Consecutive centers differ by $2cz^j=z^{j-1}+z^{j+1}$ for some
$j$ after choosing the first step along the positive real axis.
A turn is an odd multiple of $\theta$, since the normal directions
switch parity at every shared edge. The absolute turn is at most
$7\theta$. Indeed the two neighbors of a cell must have center
distance at least $2c$ by their inscribed disks. This forces
the smaller angle between the two outward normals to be at
least $\pi/3$, hence at least $4\theta$.

Take a shortest full-edge path joining a nonedge pair at distance
less than two, minimizing the number of steps over all such pairs.
Every proper subpath of at least two steps has endpoints at
distance at least two. A closer pair either shortens the choice
or gives a shortcut along a common edge. We can therefore work
with words on $\{\pm1,\pm3,\pm5,\pm7\}$ without first generating
all animals.

Start with the empty turn word, representing one step. Append
one letter, requiring that the word with its first letter removed
has already passed the distance test. Together with the previous
prefix this checks all proper subpaths. For the new endpoints
retain the word for extension only if the distance is at least
two. At smaller distance test for a full edge, overlap, contact
or positive clearance by the support calculation below. The
numbers retained at two through six steps are
\[
 8,\quad58,\quad410,\quad2866,\quad19918.
\]
No shorter path produces a legal close nonedge pair. At six
steps the following six words remain after identifying reversal
and simultaneous negation. For each we list a separating normal
$z^a$ and the corresponding projected gap.
\[
\begin{array}{lcrr}
\text{code}&\text{turns in units of }\theta&a&\text{gap}\\
\hline
\texttt{000413253442}&(-3,1,-7,-3,-1)&16&g\\
\texttt{00041334495c}&(-7,-3,-1,-5,-3)&9&g\\
\texttt{000611233440}&(-3,-3,-5,-1,-3)&13&g\\
\texttt{00061123344k}&(-5,-3,-5,-1,-3)&9&0\\
\texttt{000611233459}&(-5,-3,-1,-5,-3)&13&0\\
\texttt{00061336495c}&(-5,-3,-3,-3,-3)&11&g
\end{array}
\]
Since a path of six steps uses all seven cells, no further
attachments are possible. No proper nonconsecutive pair can
share an edge. Conversely each listed word specifies an animal,
and isometries of a path act on turns by reversal and sign.
This proves the exceptional-pair classification independently
of the total count. The calculation is implemented in
\texttt{paths.py} with integer cosine comparisons.

To see the gap directly, let $j_0=0$ and let $j_1,\ldots,j_5$
be the partial sums of the turn word. The end cells have equal
orientation. The sum of their facing supports on each tested
axis is $1+c$. Projecting the displacement onto $z^a$ gives
\[
 \sum_{s=0}^5\big(\cos((j_s-1-a)\theta)+
                   \cos((j_s+1-a)\theta)\big).
\]
Folding the angles by reflection and a half-turn gives $1+c$
for the two contacts and $2\cos(2\theta)+2\cos(5\theta)$ in the
other four cases. Put $t=\sin(\pi/22)$. Then $c=1-2t^2$ and
$\cos(5\theta)=t$, so
\[
 g=2\cos(2\theta)+2\cos(5\theta)-1-c
   =2t(1-7t+8t^3)>0
\]
since $0<t<\pi/22<1/7$. Numerically this is about $0.007644$
in circumradius units. In the two zero cases all other separating
inequalities are strict on the overlapping side. The facing
features are a vertex and an edge, so each contact is in the
relative interior of the edge.

\section{The exact census}\label{census}

For general $k$ set $z=\exp(\mathrm i\pi/k)$ and $c=\cos(\pi/k)$.
A cell of parity $p$ has outward normals $z^j$ for $j\equiv p$
modulo two and vertex offsets $z^j$ for the other parity.
Attachment along normal $j$ adds $z^{j-1}+z^{j+1}$ to its center
and sets the new parity to $j+k$ modulo two. Begin at zero with
parity zero.

For two cells with displacement $d$ test the normals of the first
and the negatives of the normals of the second. This is the
separating-axis criterion applied to their difference polygon.
If the two normal lists coincide, the sum of facing supports is
$2c$ on each axis. Otherwise the lists are disjoint and the sum
is $1+c$. A projection $\Re(dz^{-j})$ strictly above this sum
separates the cells. Equality on a maximizing axis gives contact,
and strict inequalities below the thresholds on every axis give
interior overlap. In the coincident-list case a whole edge is
shared precisely when $d=z^{j-1}+z^{j+1}$ on a tight axis.
For the separate circumdisk count we test $|d|^2<4$ only on
pairs without a common edge.

Grow one cell at a time along every side of every old cell.
Reject interior overlaps and record all new full-edge adjacencies.
Every animal is reached by deleting a leaf of a spanning tree
and reversing that deletion. To remove repetitions try every
directed full edge as a first step, rotate its direction to zero,
and try both senses of angular order. Perform breadth-first search
from the initial cell, discovering unseen neighbors in increasing
normalized direction. For each discovered cell record its parent
index followed by the direction, each as one base-32 digit from
$0,\ldots,9,\mathrm a,\ldots,\mathrm v$. Use discovery indices
starting at zero. The lexicographically first word is the code.
All these choices are intrinsic under congruence. Conversely the
word reconstructs each center and parity, so equal codes imply
congruence. The use of all edges of the figure in the search
also handles cycles.

\section{Certificates for arithmetic}

The program \texttt{regular.cpp} uses integer coefficient vectors
in powers of $z$, folding by $z^k=-1$. For an equality test we
reduce the polynomial modulo $\Phi_{2k}$ by monic division.
The input generator \texttt{roots.py} computes these polynomials
from $X^m-1=\prod_{d\mid m}\Phi_d(X)$. For the sign of an imaginary
part, equality is equivalent to the vanishing of the difference
from the conjugate. For a real part use the sum instead.

We describe the sign filters because a small tolerance alone would
not certify the two contacts. Put $S=10^{15}$. For $0\le j<k$
the real and imaginary parts of $Sz^j$ are enclosed within one
unit of the stored integers. The generator uses the first eighteen
terms of each arctangent in Machin's formula for $\pi$, with error
at most $20/(37\cdot5^{37})$. The sine and cosine series use
twenty-six terms each. The next term bound $4^{52}/52!$ suffices
for both on the arguments used. Including rational rounding gives
the claimed unit error. The other half of the circle follows by
negation.

Each center uses at most eighteen unit summands and each vertex
at most nineteen. Thus a difference coordinate has scaled error
at most $38$ and absolute value at most $38S$ before rounding.
In a comparison of coordinates use a margin of $40$. For a dot
product with a unit normal minus the support, in units of $S^2$,
the error is at most $2(38+38)S+2+2S<160S$.
For a determinant of two differences or a squared distance the
bound is $4\cdot38^2 S+2\cdot38^2<6000S$. Outside these margins
the integer sign is conclusive. Inside, the program uses the
polynomial test, including a second filter with error bounded
by the sum of absolute coefficients for an imaginary part.
Every unresolved comparison must be an algebraic equality or
the program aborts. All assertions were enabled.

For the hull we sort the vertices lexicographically and use the
two monotone chains. The turn at $a,b,c'$ is tested by the
imaginary part of $\overline{(b-a)}(c'-a)$. For cyclic hull
vertices $v_i$ the output polynomial $p$ represents
$\sum_i\overline{v_i}v_{i+1}$. The exact area in cell units is
therefore
\begin{equation}\label{area}
 \frac{\Im p(z)}{k\sin(2\pi/k)} .
\end{equation}
Integer signs compare areas and certify both sides of every
displayed rounding interval. There are at most $160$ vertices,
so the coefficient norm of the area sum is at most
$160\cdot19^2$. Coordinate products and scaled sign sums use
signed 128-bit arithmetic. Coefficients use signed 64-bit
arithmetic. The input polynomials have coefficients of absolute
value at most one, and each of at most sixteen monic reduction
steps at most doubles the largest coefficient.

\section{Extrema}

Tables~\ref{maxima} and~\ref{minima} give the certified values
rounded to four decimal places. Superscripts count inequivalent
extremizers when there is more than one. Empty positions were
outside the computation. The file \texttt{all.csv} gives exact
coefficients in ascending order for \eqref{area}, every extremal
code and the total census, including $n=2$. In all, the calculation
covers $407\,505$ classes over $68$ parameter pairs.

\begin{table}[ht]
\caption{Maximum area in cell units.}\label{maxima}
\centering\scriptsize\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$k\backslash n$&3&4&5&6&7&8&9&10\\
\midrule
5 & 3.9597 & 5.8541 & 7.9193 & 10.7082 & 13.3262 & 16.5623 & 20.0748 & 23.8636\\
7 & 3.8764 & 5.6878$^{2}$ & 8.1286 & 10.9187 & 13.9027 & 17.4298 & 20.8014 & \\
8 & 3.8410 & 5.7249$^{2}$ & 8.0355 & 10.6997 & 13.7907 & 17.1317 & 20.8995 & \\
9 & 3.8731 & 5.8543 & 8.2846 & 10.9166 & 14.1050 & 17.8284 &  & \\
10 & 3.9271 & 5.9451 & 8.3249 & 11.0666 & 14.2554 & 17.7825 &  & \\
11 & 3.9158 & 5.9368 & 8.3230 & 11.0177 & 14.2582 &  &  & \\
12 & 3.8600 & 5.8704 & 8.2751 & 11.0741 & 14.1842 &  &  & \\
13 & 3.9204 & 5.9578 & 8.3516 & 11.1128$^{2}$ & 14.3608 &  &  & \\
14 & 3.9302 & 5.9574 & 8.3885 & 11.1943 & 14.4498 &  &  & \\
16 & 3.9029 & 5.9195 & 8.3534 & 11.1567 &  &  &  & \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\caption{Minimum area in cell units.}\label{minima}
\centering\scriptsize\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$k\backslash n$&3&4&5&6&7&8&9&10\\
\midrule
5 & 3.5125 & 4.6833$^{2}$ & 5.8541 & 6.8541 & 8.1957 & 9.3666 & 10.5374 & 11.7082\\
7 & 3.6825 & 5.0968 & 6.5110 & 7.6334 & 9.3396 & 10.7538 & 12.1681 & \\
8 & 3.4142 & 4.6213$^{2}$ & 5.8284 & 7.0355$^{2}$ & 8.2426 & 9.4497$^{2}$ & 10.6569$^{2}$ & \\
9 & 3.7234 & 5.1143 & 6.2853 & 7.5383$^{2}$ & 8.9748 & 10.3082$^{3}$ &  & \\
10 & 3.5889 & 4.7597 & 6.0687$^{2}$ & 7.2249 & 8.5339$^{2}$ & 9.6902 &  & \\
11 & 3.5348 & 4.7959$^{2}$ & 6.0570 & 7.2326 & 8.5746 &  &  & \\
12 & 3.4047 & 4.5654 & 5.7261 & 6.8868$^{2}$ & 7.9641 &  &  & \\
13 & 3.7044 & 5.0570 & 6.4144 & 7.5412 & 8.8718 &  &  & \\
14 & 3.5680 & 4.7884 & 6.1360 & 7.2928 & 8.7035$^{2}$ &  &  & \\
16 & 3.5137 & 4.6748 & 5.9674$^{2}$ & 7.0928 &  &  &  & \\
\bottomrule
\end{tabular}
\end{table}

Every entry and multiplicity of Table II.1 of \cite{K} agrees
with Table~\ref{maxima}. The only maximizing full-edge graph
that is not a path occurs at $k=8,n=4$, where a three-leaf star
ties a path. In the hendecagon case with seven cells, the unique
minimum and maximum have codes \texttt{0004080c1f5c} and
\texttt{000811273246}, respectively. The complete sorted list
of $17\,507$ codes is included as \texttt{hendecagons.txt}.
The calculation proves Theorem~\ref{eleven} and settles these
finite instances of the two area problems.

\medskip
\noindent\textit{Formal verification.}
The Lean file \texttt{Item21Eleven.lean} checks the folded
projection coefficient lists and proves the strict trigonometric
inequality for the four positive gaps. The census and independent
path calculation are computer-assisted arguments outside Lean.

\clearpage
\appendix
\section{Enumeration program}
The C++ source below uses the output of \texttt{roots.py} as input.
\begingroup
\scriptsize
\begin{verbatim}
// Exhaustive edge-connected animals. Run with the certified input from roots.py.
#ifdef NDEBUG
#error Assertions must be enabled
#endif
#include <algorithm>
#include <array>
#include <cassert>
#include <cstdint>
#include <iostream>
#include <string>
#include <unordered_set>
#include <vector>
using namespace std;
using I = int64_t;
using Wide = __int128;
constexpr I scale = 1000000000000000LL;
int k,degree,phi[17];
using Poly = array<I,16>;
void put(Poly& p,int i,I a) {
    i=(i+2*k)%(2*k);
    if(i>=k) p[i-k]-=a; else p[i]+=a;
}
bool zero(Poly p) {
    for(int i=k-1;i>=degree;i--) {
        I a=p[i];
        for(int j=0;j<=degree;j++) p[i-degree+j]-=a*phi[j];
    }
    for(int i=0;i<degree;i++) if(p[i]) return false;
    return true;
}
struct Point {
    I x=0,y=0;
    Poly p{};
    Point operator+(const Point& b) const {
        Point r=*this;
        r.x+=b.x; r.y+=b.y;
        for(int i=0;i<k;i++) r.p[i]+=b.p[i];
        return r;
    }
    Point operator-(const Point& b) const {
        Point r=*this;
        r.x-=b.x; r.y-=b.y;
        for(int i=0;i<k;i++) r.p[i]-=b.p[i];
        return r;
    }
};
Point unit[32], stepVec[32];
int coord(const Point& a,const Point& b,bool imag) {
    I t=imag?a.y-b.y:a.x-b.x;
    if(abs(t)>40) return t>0?1:-1;
    Poly p{};
    for(int i=0;i<k;i++){
        I u=a.p[i]-b.p[i];
        put(p,i,u); put(p,-i,imag?-u:u);
    }
    assert(zero(p));
    return 0;
}
bool lessPoint(const Point& a,const Point& b) {
    int t=coord(a,b,false);
    return t?t<0:coord(a,b,true)<0;
}
void addCross(Poly& p,const Point& a,const Point& b) {
    for(int i=0;i<k;i++) if(a.p[i])
        for(int j=0;j<k;j++) if(b.p[j]) put(p,j-i,a.p[i]*b.p[j]);
}
int imagSign(const Poly& p) {
    Wide t=0;
    I e=0;
    for(int i=0;i<k;i++) {
        t+=Wide(p[i])*unit[i].y;
        e+=abs(p[i]);
    }
    if(t>e) return 1;
    if(t< -e) return -1;
    Poly q=p;
    for(int i=0;i<k;i++) put(q,-i,-p[i]);
    assert(zero(q));
    return 0;
}
int turn(const Point& a,const Point& b,const Point& c) {
    Wide t=Wide(b.x-a.x)*(c.y-a.y)-Wide(b.y-a.y)*(c.x-a.x);
    if(t>Wide(6000)*scale) return 1;
    if(t< -Wide(6000)*scale) return -1;
    Poly p{};
    addCross(p,b-a,c-a);
    return imagSign(p);
}
struct Cell {Point z; int parity=0;};
struct Shape {
    Cell cells[10];
    int edge[10][10]{};
    int n=1, contacts=0, close=0;
};
// Returns -2 for overlap, -1 for separation, 0 for boundary contact
// without a whole edge, or 1 plus the directed edge index.
int relation(const Cell& a,const Cell& b) {
    Point d=b.z-a.z;
    if(abs(d.x)>2*scale+40 || abs(d.y)>2*scale+40) return -1;
    bool aligned=a.parity==((b.parity+k)&1);
    I support=unit[1].x+(aligned?unit[1].x:scale);
    int tight=-1;
    for(int j=aligned?a.parity:0;j<2*k;j+=aligned?2:1) {
        Wide t=Wide(d.x)*unit[j].x+Wide(d.y)*unit[j].y-Wide(support)*scale;
        if(t>Wide(160)*scale) return -1;
        if(t>=-Wide(160)*scale) {
            Poly p{};
            for(int i=0;i<k;i++) {
                put(p,i-j,d.p[i]); put(p,j-i,d.p[i]);
            }
            put(p,1,-1); put(p,-1,-1);
            if(aligned) {put(p,1,-1);put(p,-1,-1);}
            else put(p,0,-2);
            assert(zero(p));
            tight=j;
        }
    }
    if(tight<0) return -2;
    if(aligned && zero((d-stepVec[tight]).p)) return 1+tight;
    return 0;
}
// Strict intersection of circumdisk interiors.
bool disks(const Point& d) {
    Wide t=Wide(d.x)*d.x+Wide(d.y)*d.y-4*Wide(scale)*scale;
    if(t>Wide(6000)*scale) return false;
    if(t< -Wide(6000)*scale) return true;
    Poly q{};
    addCross(q,d,d); // real part of conjugate(d)*d
    q[0]-=4;
    assert(zero(q));
    return false;
}
bool append(Shape& s,int parent,int j) {
    int n=s.n;
    assert(n<10 && j%2==s.cells[parent].parity);
    s.cells[n]={s.cells[parent].z+stepVec[j],(j+k)&1};
    for(int i=0;i<n;i++) {
        int r=relation(s.cells[i],s.cells[n]);
        if(r==-2) return false;
        if(!r) ++s.contacts;
        if(r<=0 && disks(s.cells[n].z-s.cells[i].z)) ++s.close;
        if(r>0) {
            s.edge[i][n]=r;
            s.edge[n][i]=1+(r-1+k)%(2*k);
        }
    }
    assert(s.edge[parent][n]==1+j);
    ++s.n;
    return true;
}
const string digits="0123456789abcdefghijklmnopqrstuv";
// Encode a breadth-first spanning tree in normalized edge directions.
string canonical(const Shape& s) {
    string best;
    for(int u=0;u<s.n;u++) for(int v=0;v<s.n;v++) if(s.edge[u][v]) {
        for(int sign:{-1,1}) {
            int q[10]={u}, end=1, seen=1<<u;
            string key;
            for(int a=0;a<end;a++) {
                pair<int,int> next[10];
                int count=0;
                for(int w=0;w<s.n;w++) if(!(seen>>w&1) && s.edge[q[a]][w]) {
                    int d=sign*(s.edge[q[a]][w]-s.edge[u][v]);
                    next[count++]={(d+2*k)%(2*k),w};
                }
                sort(next,next+count);
                for(int t=0;t<count;t++) {
                    auto [d,w]=next[t];
                    q[end++]=w; seen|=1<<w;
                    key+=digits[a]; key+=digits[d];
                }
            }
            assert(end==s.n);
            if(best.empty() || key<best) best=key;
        }
    }
    return best;
}
Shape decode(const string& key) {
    Shape s;
    for(size_t i=0;i<key.size();i+=2){
        int a=digits.find(key[i]), j=digits.find(key[i+1]);
        assert(a<s.n && j<2*k);
        bool valid=append(s,a,j);
        assert(valid);
    }
    return s;
}
Poly area(const Shape& s) {
    vector<Point> pts;
    for(int i=0;i<s.n;i++) for(int j=1-s.cells[i].parity;j<2*k;j+=2)
        pts.push_back(s.cells[i].z+unit[j]);
    sort(pts.begin(),pts.end(),lessPoint);
    vector<Point> hull;
    for(int dir=0;dir<2;dir++) {
        size_t start=hull.size();
        for(const auto& a:pts) {
            while(hull.size()>=start+2 &&
                 turn(hull[hull.size()-2],hull.back(),a)<=0)
                hull.pop_back();
            hull.push_back(a);
        }
        hull.pop_back();
        reverse(pts.begin(),pts.end());
    }
    Poly p{};
    for(size_t i=0;i<hull.size();i++)
        addCross(p,hull[i],hull[(i+1)%hull.size()]);
    assert(imagSign(p)>0);
    return p;
}
int compare(Poly a,const Poly& b) {
    for(int i=0;i<k;i++) a[i]-=b[i];
    return imagSign(a);
}
struct Record {
    Poly p{};
    vector<string> codes;
    void update(const Poly& a,const string& key,int sign) {
        int c=codes.empty()?1:compare(a,p)*sign;
        if(c>0) {codes.clear(); p=a;}
        if(c>=0) codes.push_back(key);
    }
    int rounded() const {
        Wide t=0;
        for(int i=0;i<k;i++) t+=Wide(p[i])*unit[i].y;
        I den=k*unit[2].y;
        int r=(20000*t+den)/(2*den);
        for(int d:{-1,1}) {
            Poly q=p;
            for(auto& a:q) a*=20000;
            q[2]-=k*(2*r+d);
            assert(imagSign(q)==-d);
        }
        return r;
    }
    void print() {
        cout<<','<<rounded()<<','<<codes.size()<<',';
        for(int i=0;i<k;i++) cout<<(i?" ":"")<<p[i];
        cout<<',';
        sort(codes.begin(),codes.end());
        for(size_t i=0;i<codes.size();i++) cout<<(i?" ":"")<<codes[i];
    }
};
void run(int limit) {
    unordered_set<string> prev={""};
    for(int n=2;n<=limit;n++) {
        unordered_set<string> next;
        for(auto& key:prev) {
            Shape a=decode(key);
            for(int i=0;i<a.n;i++) for(int j=a.cells[i].parity;j<2*k;j+=2) {
                Shape b=a;
                if(append(b,i,j)) next.insert(canonical(b));
            }
        }
        Record low,high;
        int touch=0, close=0;
        vector<string> catalog;
        for(auto& key:next) {
            Shape s=decode(key);
            assert(canonical(s)==key);
            if(s.close) ++close;
            if(k==11 && n==7) {
                catalog.push_back(key);
                if(s.close) cerr<<"close "<<key<<" "<<s.close<<'\n';
            }
            if(s.contacts) {
                touch++;
                if(k==11 && n==7) cerr<<"contact "<<key<<" "<<s.contacts<<'\n';
            }
            Poly p=area(s);
            low.update(p,key,-1); high.update(p,key,1);
        }
        sort(catalog.begin(),catalog.end());
        for(const auto& key:catalog) cerr<<"code "<<key<<'\n';
        cout<<k<<','<<n<<','<<next.size()<<','<<touch<<','<<close;
        low.print(); high.print(); cout<<endl;
        prev.swap(next);
    }
}
int main(int argc,char** argv) {
    cout<<"k,n,animals,nonedge_contact,close_pairs_present,"
          "min_1e4,min_count,min_poly,min_codes,"
          "max_1e4,max_count,max_poly,max_codes\n";
    while(cin>>k>>degree) {
        for(int i=0;i<=degree;i++) cin>>phi[i];
        for(int i=0;i<k;i++){
            unit[i]=Point{};
            cin>>unit[i].x>>unit[i].y;
            unit[i].p[i]=1;
            unit[i+k]=Point{}-unit[i];
        }
        for(int i=0;i<2*k;i++)
            stepVec[i]=unit[(i+2*k-1)%(2*k)]+unit[(i+1)%(2*k)];
        if(argc==1 || k==stoi(argv[1])) run(k==5?10:k<=8?9:k<=10?8:k<=14?7:6);
    }
}

\end{verbatim}
\endgroup
\end{document}